\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=28mm,top=26mm,bottom=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks,pdfusetitle]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}

\newcommand{\F}{\mathcal F}

\newcommand{\E}{\mathbb E}

\author{Andres Aguilera\\[2pt]{\small Independent Researcher \quad $\cdot$ \quad \href{https://orcid.org/0009-0006-3160-0684}{ORCID 0009-0006-3160-0684}}}
\date{}
\newcommand{\U}{\mathcal U}
\newcommand{\Inf}{\operatorname{Inf}}
\title{Image size of monotone subidentity maps\\ on increasing domains}
\hypersetup{pdfauthor={Andres Aguilera},pdftitle={Image size of monotone subidentity maps on increasing domains}}
\begin{document}
\maketitle
\begin{abstract}
Let $X$ be uniform on $2^I$ and let $F$ be an inclusion-preserving
map with $F(x)\subseteq x$. For every increasing family $\U$ of
density $\delta$ we prove $|F(\U)|\ge\delta\,2^{2\E|F(X)|}$.
For nonempty $\U$, equality requires that $F$ copy some bits,
discard others and replace disjoint pairs by their conjunction in
both positions. The domain may depend only on the copied bits.
These conditions suffice. An induction on influences extends the
expected interior bound for union-closed families and gives a bound
for two crossed gates. Frankl's conjecture at one half remains open.
\end{abstract}

\section{Introduction}

A map $F:2^I\to 2^I$ on a finite ground set is \emph{monotone} if
$x\subseteq y$ implies $F(x)\subseteq F(y)$. We call it a
\emph{subidentity} if $F(x)\subseteq x$ for every $x$. We identify
sets with their bit vectors. A family is increasing if it contains
every superset of each of its members. Throughout, $X$ is uniform
on the \emph{whole} cube, even when we count outputs on a smaller
domain. All logarithms are binary.

\begin{theorem}\label{image}
Let $F$ be a monotone subidentity and $\U\subseteq 2^I$ increasing,
of density $\delta=|\U|/2^{|I|}$. Then
\begin{equation}\label{bound}
 |F(\U)|\ \ge\ \delta\,2^{2\E|F(X)|}.
\end{equation}
For $\U\ne\varnothing$ there is equality precisely under the following
two conditions.
\begin{enumerate}
\item The coordinates partition into copies ($F_i=x_i$), discarded
bits ($F_i=0$) and disjoint pairs $\{i,j\}$ with $F_i=F_j=x_ix_j$.
\item Membership in $\U$ depends only on the set $C$ of copies,
meaning that inputs agreeing on $C$ are either both in $\U$ or both outside it.
\end{enumerate}
\end{theorem}

For a union-closed family $\F$ containing $\varnothing$, the interior
$R(x)=\bigcup\{A\in\F:A\subseteq x\}$ is a monotone subidentity with
image $\F$. Taking the whole cube recovers the expectation bound and
the equality cases of \cite[Theorem~1]{A}. In that case equality means
that $\F$ consists of all unions of disjoint blocks of size one or two,
with unused points allowed. Conversely such blocks give exactly the
displayed coordinate rules. The argument below replaces the two changes
of measure in \cite{A} by choosing a coordinate through its influences.
It needs neither idempotence nor closure of the image under union.
For example, $F(x)=(x_1x_3,x_2x_3,x_1x_2x_3)$ takes $101$ to $100$
and then to $000$. Its image contains $100$ and $010$ but misses $110$.

Frankl's conjecture asks for a point in at least half the members of
every finite union-closed family with nonempty union. It remains open.
The expectation in \eqref{bound} uses a uniform input, whereas that
question concerns a uniform member of the family.

\section{Choosing a coordinate}

Write $F_i(x)=x_i m_i(x_{-i})$, where $m_i$ is the increasing Boolean
function obtained by setting $x_i=1$ in $F_i$. This representation
uses the subidentity assumption. Let $\Inf_j m$ be the probability
over the other uniform bits that the two values of $m$ at bit $j$
differ. For increasing $m$ it is the difference of the two conditional
means. Put
\[
 p_i=\E m_i,\qquad D=\sum_i p_i=2\E|F(X)|,\qquad
 e_i=\sum_{j\ne i}\Inf_j m_i,\qquad d_i=\sum_{j\ne i}\Inf_i m_j .
\]
The two influence sums agree after summing over $i$. For $I\ne\varnothing$
we may therefore start with any $i$ for which $d_i\ge e_i$.

\begin{lemma}\label{variance}
An increasing Boolean function $m$ of mean $p$ satisfies
$\sum_j\Inf_j m\ge4p(1-p)$. At $p=1/2$ equality forces $m$ to be
a single input bit.
\end{lemma}
\begin{proof}
Products of the independent signs $2x_j-1$, indexed by subsets $S$,
are orthonormal by independence and form a basis by counting. If
$a_S$ are the coefficients of $m$, the squared norm after subtracting
the mean is $\sum_{S\ne\varnothing}a_S^2=p(1-p)$. Taking the difference
at bit $j$ doubles every coefficient containing $j$ and removes that
bit from its product. All other terms cancel. The mean square difference
is $\Inf_j m$, hence the total is $4\sum_S |S|a_S^2$.
Equality leaves only the constant and linear terms. In an increasing
affine Boolean function each nonzero bit difference is constantly one.
There can be at most one such difference, and mean $1/2$ requires one.
\end{proof}

For the chosen bit put $p=p_i$ and $d=d_i$. The lemma gives
\begin{equation}\label{cases}
 d\ge 2p\quad(p\le1/2),\qquad
 d\ge 2(1-p)\ge-\log p\quad(p\ge1/2).
\end{equation}
The first inequality is strict for $0<p<1/2$. The last is the chord
bound for $-\log p$ on $[1/2,1]$, strict in the interior.

\section{Induction on the cube}

\begin{proof}[Proof of the inequality in Theorem~\ref{image}]
The empty domain and dimension zero are immediate. For $b=0,1$
let $\U_b$ be the section at $x_i=b$, of density $\delta_b$ in the
smaller cube, and let $F^{(b)}$ be the restricted map with output
bit $i$ deleted. Both maps satisfy the hypotheses and the sections
are increasing, with $\U_0\subseteq\U_1$. Put
$D_b=2\E|F^{(b)}(X_{-i})|$. Then
\[
 \delta=(\delta_0+\delta_1)/2,\qquad
 D=p+(D_0+D_1)/2,\qquad D_1-D_0=d.
\]
Indeed each remaining input bit is independent of its own restricted
mask, whose change of mean is its influence from $i$.

If $p\le1/2$, project the outputs of the upper section. By induction
and \eqref{cases}, $D_1=D-p+d/2\ge D$, whence
\[
 |F(\U)|\ge |F^{(1)}(\U_1)|\ge \delta_1 2^{D_1}\ge\delta 2^D .
\]
If $p\ge1/2$, use the whole lower section and restrict the upper
one to $E=\{m_i=1\}$. The density of $\U_1\cap E$ is at least
$\delta_1p$ by positive association \cite{H,K}. Indeed, conditioning
on the last bit, the expected conditional covariance of increasing
indicators is nonnegative by induction from zero bits. The covariance
of their conditional means is nonnegative since both increase on two
points. Adding these terms proves the assertion.

The two selected images have different output bits at $i$. Induction
on the two increasing domains gives
\[
\begin{aligned}
 |F(\U)|&\ge\delta_0 2^{D_0}+\delta_1p2^{D_1}\\
 &\ge\delta(2^{D_0}+p2^{D_1})\\
 &\ge\delta\,2^{(D_0+D_1)/2}\,2\sqrt p\ \ge\ \delta\,2^D .
\end{aligned}
\]
The second step follows from $\delta_1\ge\delta_0$ and $p2^d\ge1$.
The last line uses the arithmetic--geometric mean inequality and
$2\sqrt p\ge2^p$, the same chord bound as in \eqref{cases}.
\end{proof}

\section{Equality}

\begin{proof}[Proof of the equality statement in Theorem~\ref{image}]
Assume equality with $\delta>0$. We can begin the induction with
\emph{each} $i$ satisfying $d_i\ge e_i$. Strictness in \eqref{cases}
excludes $0<p_i<1/2$, and the strict chord bound in the last line
excludes $1/2<p_i<1$. For $p_i=0$ or $1/2$ use the first branch.
It forces $d_i=2p_i=e_i$ by Lemma~\ref{variance}, and
$\delta_1=\delta_0$. Nested sections of equal size are identical,
so this bit is unrestricted in $\U$. For $p_i=1$, equality in the
arithmetic--geometric mean step gives $d_i=0=e_i$.

Thus no coordinate has $d_i>e_i$. The equality of their sums forces
$d_i=e_i$ everywhere, so the conclusions hold for every coordinate.
In particular $\U$ depends only on the copies. Each nonconstant mask
reads a single other bit by Lemma~\ref{variance}. Constant masks have
$d_i=0$, so nobody reads their bits. Each remaining bit is read
exactly once since $d_i=1$. The resulting permutation splits into
cycles of length at least two.

The cycles are completely free in the domain. Their image sizes
multiply, with an additional factor $|\pi_C\U|$ for the projection
onto the copies. On a cycle of length $k$, the consecutive products
contribute $k/2$ to $D$, so the proved inequality on its full cube
gives at least $2^{k/2}$ outputs. For odd $k$ the bound is strict by
integrality. For even $k\ge4$, fixing alternate inputs to one gives
$2^{k/2}$ distinct outputs, each free bit repeated twice. Setting
exactly two adjacent inputs to one gives an extra output of weight
one. Since $\delta=|\pi_C\U|/2^{|C|}$, any strict cycle bound would
make \eqref{bound} strict. Only pairs remain.

Conversely, for $r$ pairs and a domain depending only on the copies,
$|F(\U)|=|\pi_C\U|2^r$ and $D=|C|+r$, giving equality.
\end{proof}

\section{Crossed gates and scope}

\begin{corollary}
For disjoint finite $A,B$, let $f:2^A\to2^B$ and $g:2^B\to2^A$ be
monotone. On increasing domains $\mathcal S,\mathcal T$ of densities
$\alpha,\beta$, respectively, the map $F(S,T)=(S\cap g(T),T\cap f(S))$
satisfies
\[
 |F(\mathcal S\times\mathcal T)|\ge
 \alpha\beta\,2^{\E|g(T)|+\E|f(S)|}
\]
for independent uniform $S,T$ on the two full cubes. For nonempty
domains equality holds exactly when the masks are constant or read
each other's input bits across disjoint pairs, and the domains
depend only on bits with constant-one masks.
\end{corollary}
\begin{proof}
Each input bit is independent of its mask. Thus twice the mean output
size is the displayed exponent. Apply Theorem~\ref{image}, observing
that a nonconstant mask can only read across the partition.
\end{proof}

The theorem extends the expectation result of \cite{A}. It makes no
assertion about the variance of the loss for general maps. Frankl's
conjecture at one half remains open.

\paragraph{Exact checks.}
For $n=4$ the code tests all $160\,000$ maps against all $168$
increasing domains by integer powers. There are $345$ equalities on
nonempty domains, including $43$ on the full cube. As a check, with
$c$ copies the count is $\binom nc M_{n-c}(A_c-1)$, where $A_c$ counts
increasing families on $c$ bits and $M_j$ counts matchings on $j$
labelled points, including the empty matching. Choose the copies, pair
some remaining points, then choose a nonempty increasing domain on
the copies.

\section*{Acknowledgments and AI-assisted research}
AI tools assisted in developing and checking the proofs, writing the
verification code and preparing the manuscript. The finite checks are
independent of the proofs. The results have not been formally verified.

\end{document}